\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[width=158mm,top=24mm,bottom=26mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Breaking the 5/24 Sup-Norm Barrier on Compact Arithmetic Quaternion Surfaces},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Sup norms of Hecke-Maass eigenfunctions on compact arithmetic surfaces},
  pdfkeywords={quaternion algebras, Hecke operators, sup norms, Weyl differencing}
}
\newtheorem*{theorem}{Theorem}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title{Breaking the 5/24 Sup-Norm Barrier on Compact Arithmetic Quaternion Surfaces}
\makeatletter
\let\paperTitle\@title
\renewcommand{\@title}{\parbox{.72\textwidth}{\centering\paperTitle}}
\makeatother
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-01}

\begin{document}
\maketitle
\begin{abstract}
On each fixed compact arithmetic surface attached to a maximal order in an
indefinite rational quaternion division algebra, we prove the bound
\(\|\phi\|_\infty\ll_{D,\mathcal O}\lambda^{5/24-10^{-18}}\) for every
\(L^2\)-normalized weight-zero Hecke--Maass eigenfunction of Laplace eigenvalue
\(\lambda=1/4+T^2\) with \(T\ge1\).
The saving comes from cancellation among Hecke returns of square norm.
The reduced norm is anisotropic over the rationals, so a single norm shell
contains no rational line. We factor a return into two quaternions of equal
norm and localize their difference in a box before applying Cauchy--Schwarz.
The resulting triples of equal norm admit simultaneous shifts in a rank-two
lattice, along which the common norm can vary. We count triples on exceptional
lattices and use a polynomial estimate in ten real variables to detect a
nonzero derivative of the phase on the remaining lattices. A comparison of
twenty-fifth derivatives and twenty-three steps of Weyl differencing yield the
required cancellation. A uniform count near the rotation axis controls short
returns, including those near elliptic points. We also construct the positive
ideal generators by a five-variable circle method and derive the amplified
pre-trace inequality directly on the compact quotient.
\end{abstract}

\section{The sup-norm bound}\label{sec:1}

Let \(D/\mathbb Q\) be an indefinite quaternion division algebra of reduced
discriminant \(D_0>1\). Fix a maximal order \(\mathcal{O}\) and a real splitting
\(D\otimes_{\mathbb Q}\mathbb R\simeq M_2(\mathbb R)\). Write
\(Q=\operatorname{nrd}\), let \(\bar a\) denote quaternion conjugation, and put
\([a,b]=(Q(a+b)-Q(a)-Q(b))/2\). At the real place \(Q\) is the determinant
and conjugation is adjugation. The group of units of norm one gives
\(\Gamma_D=\mathcal O^1/\{\pm1\}\subset\mathrm{PSL}_2(\mathbb R)\).
We abbreviate \(\Gamma_D\) to \(\Gamma\) and equip
\(X=\Gamma_D\backslash\mathbb H\) with hyperbolic area.

\begin{theorem}
For every such \(D\) and maximal order \(\mathcal O\), let \(\phi\) be a
smooth weight-zero Hecke--Maass eigenfunction on \(X\) of \(L^2\)-norm one
and Laplace eigenvalue \(\lambda=1/4+T^2\), \(T\ge1\). Then
\[
 \|\phi\|_\infty\ll_D (1/4+T^2)^{5/24-\delta},
 \qquad \delta=10^{-18}.
 \tag{1}\label{eq:1}
\]
It suffices that \(\phi\) be an eigenfunction of the operators
\eqref{eq:15} at primes outside the fixed finite set determined by the order
in Section~\ref{sec:3}. The bound holds at every point of \(X\), including
orbifold points.
\end{theorem}

The implied constant is allowed to depend on \(D\) and \(\mathcal O\).
The subscript \(D\) in \eqref{eq:1} suppresses the choice of maximal order
as explained in Section~\ref{sec:2.4}. We make no assertion of uniformity
in the discriminant or of a bound for arbitrary Eichler orders.

\paragraph{Spectral and level aspects.}
Iwaniec and Sarnak~\cite{IS} obtained the exponent \(5/24+\epsilon\)
in the eigenvalue. In their study of the \(L^6\) norm on compact
quaternion surfaces, Hou and Huang~\cite[Eq.~(1.4)]{HH} retain the
Iwaniec--Sarnak estimate as the unbroken general sup-norm benchmark.
Their parameter is our \(T\), so the bound \(T^{5/12+\epsilon}\)
there is \(\lambda^{5/24+\epsilon}\) here, after rescaling \(\epsilon\).
Huang~\cite{Huang} obtained a stronger spectral estimate for the
special family of dihedral Maass forms.

Hybrid bounds for newforms include the work of Templier~\cite{Templier}
and Saha~\cite{SahaHybrid}, with the powerful-level problem also
treated in~\cite{SahaJEMS}. For compact arithmetic surfaces,
Saha~\cite{SahaCompact} and Hu and Saha~\cite{HuSaha} study the level
and depth aspects. The theta-function approach of Khayutin and
Steiner~\cite{KS}, Khayutin, Nelson and Steiner~\cite{KNS}, and
Steiner~\cite{Steiner} relates the problem to fourth moments in the
weight, level and hybrid aspects. Assing and Toma~\cite{AT} use the
orbit method for a hybrid bound at prime-power level. Here we fix the
quotient and vary the Laplace eigenvalue.

\paragraph{The division obstruction.}
The square-determinant argument of Peng and Wu (2027)~\cite{PW} for
the full modular surface motivates our choice of Hecke indices.
The Jacquet--Langlands correspondence does not transfer pointwise
\(L^\infty\) bounds. The compact quotient has no cusps, and the reduced
norm is anisotropic over \(\mathbb Q\). For every nonzero \(h\in D\),
we have \(Q(h)\ne0\) and
\begin{equation*}
         Q(a+t h)=Q(a)+2t[a,h]+t^2Q(h).
 \tag{O1}\label{eq:O1}
\end{equation*}
Consequently the split operation of varying a column while keeping
the first columns fixed has no rational analogue on a fixed norm shell.
Real conjugation simplifies the distance formula but does not make the
matrix entries independently integral.

We first construct global positive generators using a five-variable
circle method for \(Q(\alpha)=ph^2\). After factoring the returns,
we group the differences \(B-A\) in small boxes \emph{before}
Cauchy--Schwarz, keeping \(A\) in the outer sum. The expanded sum
involves \(A,B,C\) of equal norm with \(C-B\) short. Once both differences
are fixed, a rank-two lattice of simultaneous shifts moves all three
quaternions. Their common norm varies quadratically. A polynomial on the
limiting real constraint set detects oscillation even though the two
distances being subtracted are close.

All citations are for comparison. We give a self-contained proof,
including compactness and the arithmetic of the Hecke operators in
Sections~\ref{sec:2}--\ref{sec:4}. Sections~\ref{sec:5}--\ref{sec:9}
give the uniform return estimate and the cancellation argument.
Sections~\ref{sec:10}--\ref{sec:11} construct and apply the compact
pre-trace inequality.

\paragraph{Parameters and conventions.}
The real parameters and the integer block length used below are
\[
 b=10^{-14},\quad \xi=10^{-15},\quad T=P^{6-\xi},\quad
 V=P^{2/5},\quad H=\lfloor P^{0.22}\rfloor,\quad \kappa=10^{-8}.
 \tag{2}\label{eq:2}
\]
Decimals denoting exponents are exact. We may start with \(P\) sufficiently large in
terms of the fixed arithmetic data. We suppress those data in constants. We write
\(P^\epsilon\) for a loss available for every positive \(\epsilon\), with a
corresponding constant. Finitely many such losses can be combined by dividing the
initial exponent among them. Logarithms are included in this convention. We use
\(\tau(n)\ll_\epsilon n^\epsilon\) for the number of divisors. Indeed \(j+1\le 2^j\le
p^{j\epsilon}\) for large primes, and \((j+1)p^{-j\epsilon}\) is bounded in \(j\) for
each of the finitely many other primes.

\section{Lattices, orders and local ideals}\label{sec:2}

We use Euclidean lengths on fixed real spaces. Bounded invertible changes of coordinates
with bounded inverses only change comparison constants. The following three lattice
estimates will be used repeatedly.

\paragraph{Rank two.} A shortest vector in a two-dimensional lattice of area \(L\) has
length \(s\ll\sqrt L\). Complete it to a basis, subtract a multiple of it to make the
parallel component at most \(s/2\), and use minimality. The second length is comparable
to \(L/s\). This gives a covering radius \(O(L/s)\) by rounding, and by counting along
parallel lines the number in any translated ball of radius \(R\) is
\[
             \ll 1+R/s+R^2/L.
 \tag{3}\label{eq:3}
\]

\paragraph{Successive minima.} In fixed dimension \(k\) take successively shortest
independent vectors of lengths \(s_1\le\cdots\le s_k\). In orthonormal coordinates
adapted to their successive spans, divide coordinate \(i\) by \(s_i\). A nonzero lattice
vector with last nonzero coordinate \(j\) originally had length at least \(s_j\), so now
has length at least one. Disjoint balls of radius \(1/2\) modulo this lattice give
\(\prod_i s_i\ll_k\operatorname{covol}\). The reverse inequality follows from the
determinant of the independent vectors. Rounding in their span gives covering radius
\(O_k(s_k)\). In particular when \(R\gg s_k\) with a fixed positive comparison constant,
a ball contains \(O_k((R+s_k)^k/\operatorname{covol})\) points, by using nearest-point
cells of volume the covolume. These cells tile up to ties on null sets by translation.

\paragraph{Orthogonal lattices.} In \(\mathbb Z^4\) the lattice in a rational plane and
that in its Euclidean orthogonal complement have the same covolume. Indeed a basis of
the first extends to an integral basis, since the lattice is saturated. Project the
remaining basis vectors onto the complement. The projected lattice has reciprocal
covolume by the block determinant and its dual is exactly the integral lattice in the
complement. The argument works in every dimension. In particular a primitive integer
normal gives a hyperplane lattice of covolume its length. The basis extension used here
follows by integer row and column operations, reducing a nonzero entry to the gcd by
Euclidean division, then repeating in the remaining block. Saturation forces every
resulting diagonal invariant to be one. The same reduction over \(\mathbb Z_\ell\) uses
an entry of smallest valuation.

\subsection{Local orders}\label{sec:2.1}

Write \(D_\ell=D\otimes_{\mathbb Q}\mathbb Q_\ell\) and
\(\mathcal O_\ell=\mathcal O\otimes_{\mathbb Z}\mathbb Z_\ell\).
The primes dividing \(D_0\) are the division primes. To recall the
local dichotomy, over an algebraic closure the two anticommuting
quaternion generators with squares \(a,b\ne0\) may be represented by
\(\operatorname{diag}(\sqrt a,-\sqrt a)\) and the matrix with rows
\((0,b),(1,0)\). The four basis matrices are independent. If
\(D_\ell\) has a nonzero nonunit \(x\), the left ideal \(D_\ell x\)
has dimension two, and left multiplication on it is faithful. Both
facts can be checked after that scalar extension, where \(x\) has rank
one and the action is the usual action on a column. Comparing dimensions
gives \(D_\ell\simeq M_2(\mathbb Q_\ell)\). Otherwise \(D_\ell\) is
a division algebra.

Elements of an order have integral trace and norm. Multiplication preserves a finite
free lattice, so its eigenvalues are integral over the base ring, and the two roots of
the reduced quadratic are the eigenvalues in a splitting, each repeated twice for left
multiplication. Their rational sum and product are integral. In particular the order is
stable under the bar.

We use lattices locally by tensoring with \(\mathbb Z_\ell\). Local prescriptions equal
to a given lattice outside finitely many primes are equivalent to a single global
lattice. To see this, bound them between \(N\) times and \(1/N\) times the given
lattice, and take the indicated subgroups of the finite quotient by the Chinese
remainder theorem. Inclusions, equality and closure under multiplication can be tested
locally. In particular a maximal order is locally maximal, since a strict local
enlargement could be patched.

At a split finite place a maximal order is the endomorphism ring of a rank-two \(\mathbb
Z_\ell\)-lattice. Indeed acting by the order on the standard lattice and taking the sum
gives an invariant full lattice, and maximality gives equality with its endomorphism
ring. In those coordinates a right ideal lattice consists of matrices with both columns
in the same lattice \(L\), by multiplication by matrix units. It is \(aM_2(\mathbb
Z_\ell)\) for a basis matrix \(a\) of \(L\). Left ideals use rows. For an integral right
ideal the index is the square of the column index. Index \(\ell^2\) ideals correspond to
lines in \(\mathbb F_\ell^2\).

\subsection{The division primes, including two}\label{sec:2.2}

At a division prime the norm detects integrality as follows. On the local division
algebra put \(v(x)=v_\ell(Q(x))\) and \(v(0)=+\infty\). If \(v(x)\ge0\), the trace is
integral. Otherwise the reduced polynomial after scaling by the trace would be
\(Z^2-Z+c\) with \(c\in\ell\mathbb Z_\ell\), with two distinct roots by lifting the
simple roots modulo \(\ell\). Such a split polynomial cannot be the reduced polynomial
of a nonscalar in a division algebra, and the scalar case is immediate. Simple roots
lift by correcting one base-\(\ell\) digit at a time using the derivative. The identity
\(Q(1+x)=1+\operatorname{trd}(x)+Q(x)\) and multiplicativity now give the ultrametric
inequality for \(v\), by factoring out the summand of smaller valuation. Thus
\[
 R=\{v\ge0\},\qquad \mathfrak P=\{v>0\}
 \tag{4}\label{eq:4}
\]
are a ring and its unique maximal ideal. The ring is a full lattice by homogeneity and
the positive minimum of \(|Q|_\ell\) on the compact unit sphere in any coordinate norm.
It contains every order and hence equals \(\mathcal O_\ell\).

Some element has odd valuation. Otherwise \(\mathfrak P=\ell R\) and the norm on
\(R/\ell R\) would be an anisotropic quadratic in four variables over \(\mathbb
F_\ell\). The number of zeros modulo \(\ell\) is the sum of \(1-Q^{\ell-1}\) over the
four coordinates, which vanishes in the field. Every monomial has an exponent less than
\(\ell-1\) in some coordinate, whose power sum is zero. For exponent zero this is the
sum of \(\ell\) ones, and for an exponent \(0<j<\ell-1\) one may multiply the summation
variable by a unit whose \(j\)-th power differs from one, available by the polynomial
root bound.

This contradicts having only one zero. Scaling gives an element \(\pi\) of valuation
one. Hence \(\mathfrak P=\pi R=R\pi\), \(\mathfrak P^2=\ell R\), and every one-sided
ideal lattice is a power of \(\mathfrak P\) by taking an element of least valuation. The
index of \(\mathfrak P\) is \(\ell^2\), by the equal successive indices.

The residue division ring has dimension two over \(\mathbb F_\ell\) and is a field,
since a nonscalar together with \(1\) forms a basis, so all elements commute. Trace
vanishes modulo \(\ell\) on \(\mathfrak P\) by the same simple-root argument. The
reduced trace and norm therefore descend, and are the field trace and norm by the
quadratic equation for a nonscalar and directly for scalars. The trace is onto (also in
characteristic two by \(x+x^\ell\)), and the norm maps onto the units of the prime field
since \(x^{\ell+1}=1\) has at most \(\ell+1\) roots.

A unit norm can be lifted to any prescribed unit by successive multiplication by
\(1+\ell^j u\), \(j\ge1\), using the trace for the correction modulo \(\ell^{j+1}\). In
particular
\[
 Q(R^\times)=\mathbb Z_\ell^\times,\qquad
 Q(\mathfrak P^j)\text{ generates }\ell^j\mathbb Z_\ell .
 \tag{5}\label{eq:5}
\]
There is no line choice at these places. We only use Hecke indices prime to \(D_0\).

In particular, the unit correction works unchanged at \(\ell=2\).
For \(k\ge1\), multiplying by \(1+\ell^k u\) multiplies the norm
by \(1+\ell^k\operatorname{trd}(u)\) modulo \(\ell^{k+1}\), since
\(2k\ge k+1\). Surjectivity of the trace supplies each digit.

\subsection{Local quadratic embeddings}\label{sec:2.3}

The local quadratic embedding condition can be seen in these same coordinates. Any monic
irreducible quadratic over the prime field has a root in the residue field of size
\(\ell^2\). Indeed it divides \(X^{\ell^2}-X\) by evaluating in its own quotient field,
and the latter polynomial splits in the residue field since all \(\ell^2\) elements
satisfy it. Lift such a root for a monic integral lift of the polynomial, using
successive corrections within the commutative subalgebra generated by an initial lift.
The derivative is a unit and the usual Newton correction doubles the valuation of the
error. This gives an unramified field \(E\), with ring of integers generated by the lift
(independent residues of the two basis elements test integrality after scaling). Its
units have every unit norm by the preceding residue and lifting argument. We can take
\(E=\mathbb Q_\ell(\sqrt d)\) with \(d\) a nonsquare unit for odd \(\ell\), and \(d=5\)
at two by lifting \(Z^2-Z-1\).

A nonzero trace-zero quaternion perpendicular to \(\sqrt d\) in the trace-zero space
anticommutes with it, by polarizing the square. Call this quaternion \(j\). Then
\(D_\ell=E+Ej\), \(j a=\bar a j\), and \(j^2\) is scalar. Its valuation in the base
field is odd, since otherwise it would be an \(E\)-norm and \(Q(a+j)=N_E(a)-j^2\) would
vanish for some \(a\). Multiplying \(j\) by a suitable element of \(E\) gives
\[
 j^2=\ell,\qquad Q(a+cj)=N_E(a)-\ell N_E(c),\qquad
 R=\mathcal O_E+\mathcal O_E j .
 \tag{6}\label{eq:6}
\]
The last equality follows from opposite valuation parities. In these
coordinates the full set of relations at \(\ell\mid D_0\) is
\begin{equation*}
 \mathcal O_\ell=\mathcal O_E+\mathcal O_E j,\quad
 j^2=\ell,\quad ja=\bar a j,\quad
 \mathfrak P_\ell=\ell\mathcal O_E+\mathcal O_E j,\quad
 \mathfrak P_\ell^2=\ell\mathcal O_\ell .
 \tag{O2}\label{eq:O2}
\end{equation*}
Indeed \(Q(a+cj)\) has positive valuation exactly when
\(a\in\ell\mathcal O_E\) and \(c\in\mathcal O_E\). In particular the
maximal ideal has index \(\ell^2\) and norm ideal \((\ell)\).

A split quadratic algebra cannot inject, by its idempotents. Every quadratic field
injects. To see this, scale its nonsquare radicand to valuation zero or one. A
trace-zero square has the form \(d x^2+\ell N_E(c)\). Valuation one is covered by
\(x=0\), and odd-prime nonsquare units are in the square class of \(d\) by simple
lifting. At two a unit congruent to five modulo eight is in the class of five, and for
residues three or seven take \(x=1\) since \((a-5)/2\) is a unit for such a radicand
\(a\). Odd squares are one modulo eight and every such unit is a square by lifting a
square modulo \(2^k\), \(k\ge3\), via adding \(2^{k-1}\) to the odd root if needed.

The intersection of the field with \(R\) is its full local integer ring, by~\eqref{eq:4}
and the integral trace argument. Thus optimality at a division prime forces a maximal
local quadratic order. At a split prime the regular action on a quadratic order embeds
it optimally in the endomorphism ring of its underlying lattice, since a multiplier
preserving the lattice must send one into it. Our counting estimates will require no
global embedding multiplicity formula.

For an imaginary quadratic field of radicand \(a<0\), this requires
\(a\) to remain a nonsquare at every \(\ell\mid D_0\). After removing
even powers of \(\ell\), valuation one is allowed. For valuation zero the
allowed units are nonsquares modulo odd \(\ell\), or units congruent to
\(3,5,7\bmod 8\) at two. An optimally embedded quadratic order
therefore has conductor prime to \(D_0\). A smaller order can still be
contained nonoptimally.

\subsection{Finiteness and compactness}\label{sec:2.4}

A right \(\mathcal O\)-ideal lattice \(I\) means a full rational lattice stable on the
right. Its left order consists of the elements preserving it by left multiplication.
Locally \(I=a_\ell\mathcal O_\ell\) by the preceding descriptions. Its left order is
locally \(a_\ell\mathcal O_\ell a_\ell^{-1}\), as is seen by testing a lattice basis.

Define equivalence by left multiplication by an element of \(D^\times\) of positive
norm. There are finitely many classes. First allow either sign, and take a nonzero
\(x\in I\) of length \(\ll\operatorname{covol}(I)^{1/4}\) by the lattice argument. Then
\(x^{-1}I\) contains \(\mathcal O\) and has covolume
\(\operatorname{covol}(I)/|Q(x)|^2\gg1\) by the real multiplication determinant. Only
finitely many such over-lattices exist by bounded index. The positive-sign refinement
costs at most a factor two.

Moreover every maximal order is a left order of this kind, by the local conjugacy proved
above and patching the lattices \(a_\ell\mathcal O_\ell\). Thus there are finitely many
types up to positive rational conjugation. Real splittings are conjugate by changing
basis (use the images of the matrix units), and even conjugation of negative determinant
gives an isometry using complex conjugation on the plane. Consequently we can take the
maximum of fixed-order and compact-lift
constants over finitely many representatives for a given \(D\).

\paragraph{Compact lifts.}
For \(g\in\mathrm{SL}_2(\mathbb R)\), the lattice \(\mathcal O g\)
in the real matrix space has constant covolume, since right multiplication
has determinant \((\det g)^2=1\). The successive minima estimate gives
\(0\ne a\in\mathcal O\) with \(\|ag\|\ll1\). Thus \(Q(a)=\det(ag)\)
is a nonzero integer of bounded absolute value. There are only finitely
many possibilities for \(a\mathcal O\), of index \(Q(a)^2\), since
every sublattice of index \(j\) contains \(j\mathcal O\). For each
occurring ideal and sign of \(Q(a)\) fix one generator \(a_0\) of
that sign. Then \(a=a_0\gamma\) with \(\gamma\in\mathcal O^1\), so
\(\|\gamma g\|=\|a_0^{-1}ag\|\ll1\). The closed bounded subset of
determinant-one matrices so obtained is compact. Its image under
\(g\mapsto gi\) supplies a compact set of lifts covering \(X\).

\section{Positive generators for the Hecke indices}\label{sec:3}

We prove that outside a fixed finite set of primes all right ideals of index \(n^2\),
with \(n\) supported outside the set, have generators of norm \(n\). The argument below
supplies the global step so that no strong approximation or norm theorem is required.

\subsection{Neighbor maps and the Dickson orbit-stabilizer argument}\label{sec:3.1}

At a split prime \(\ell\), the index \(\ell^2\) right subideals of \(I\) are the
\(\ell+1\) lines in the reduction of its local column lattice. The norm-one units of the
left order of \(I\) act transitively on these lines for all sufficiently large \(\ell\),
simultaneously for all \(I\). It suffices by equivalence and finiteness to prove this
for one fixed left order at a time.

Choose noncommuting trace-zero elements \(a_1,a_2\) in that order whose squares are
positive integers. In the real trace-zero space the positive-square cone is open and
nonempty, and the centralizer of a nonscalar matrix is the span of that matrix and the
identity (use a basis \(v,av\)). Thus rational approximation and clearing denominators
suffice. Each square \(d_i\) is nonsquare by division.

There is a unit \(g_i=x_i+y_i a_i\) of norm one and infinite order with integer
coefficients and \(y_i\ne0\). Indeed for \(d=d_i\), pigeonholing the fractional parts of
\(j\sqrt d\) for \(0\le j\le N\) gives infinitely many distinct pairs \(x,y\) with
\(y>0\), \(x>0\), \(|x-y\sqrt d|\le1/N\), \(y\le N\), as \(N\) grows. Their nonzero
norms \(x^2-dy^2\) are bounded. Take two with the same norm and the same coefficient
residues modulo its absolute value. Their quotient in the quadratic field is integral in
\(\mathbb Z[\sqrt d]\), by multiplying by the conjugate, and the larger divided by the
smaller is greater than one.

The reductions of \(g_1,g_2\) have no common eigenline even over the algebraic closure
for large \(\ell\), since \(g_1g_2-g_2g_1\) has nonzero norm. Both projective orders
exceed 60, by excluding finitely many primes at which a power through 60 becomes scalar.
Indeed each such power \(g\) has \(2g-\operatorname{trd}(g)\ne0\) over \(\mathbb Q\),
and reduction to a scalar would force this fixed nonzero lattice vector into \(\ell\)
times the order.

\paragraph{Projective orbits.} We justify transitivity directly. Let \(G\) be the finite
projective image. If \(\ell\mid |G|\), it contains an element of order \(\ell\). Indeed
cyclic rotation of the \(\ell\)-tuples with product one leaves only the constant tuples
fixed and the total is divisible by \(\ell\). Such an element is conjugate to a
nontrivial translation over \(\mathbb F_\ell\) by its two-dimensional Jordan form. Its
powers are transitive off its unique fixed point, and some element moves that point.
This proves transitivity.

Otherwise every nonidentity element has two fixed points on the algebraic projective
line. A point stabilizer is cyclic, since after moving the point to infinity the linear
part injects it into the multiplicative field group (the translation kernel would have
order divisible by \(\ell\)). A finite multiplicative subgroup is cyclic by taking an
element of the exponent of the group, obtained by combining prime-power parts, and using
the root count for that exponent. Counting nonidentity fixed-point incidences by orbits
with stabilizer sizes \(s_i>1\) gives
\[
                   \sum_i(1-1/s_i)=2-2/|G|.
 \tag{7}\label{eq:7}
\]
With \(|G|>60\) there are two or three such orbits. Two would give two global fixed
points. In the three-orbit case order the sizes increasingly. The reciprocal sum exceeds
one, so the list is \((2,2,k)\) or \((2,3,k)\) with \(3\le k\le5\). The latter gives
order at most 60. For \((2,2,k)\) the orbit of size \(|G|/k=2\) is preserved, and an
element exchanging two points has order two (in suitable coordinates it acts by
\(c/z\)). Hence both chosen elements fix the two points individually, again impossible.

\paragraph{Commuting involutions.}

Enlarge a finite set \(S\) to include all exceptions and all division primes. For
\(\ell\notin S\) every index \(\ell^2\) step from a class therefore leads to one class,
denoted by \(F_\ell\) of the starting class. These maps are involutions since a subideal
\(J\) in such a step lies between \(I\) and \(\ell I\), with both steps of index
\(\ell^2\). Steps at distinct primes commute by making the local choices independently.
Every inclusion of index \(n^2\) supported away from \(S\) is a chain of such steps by
taking chains of column lattices. Thus for a prime \(p\notin S\) it suffices to find
\[
       \alpha\in\mathcal O,\quad 0\ne h\in\mathbb Z,\quad
       Q(\alpha)=p h^2,\qquad \ell\nmid h\quad(\ell\in S).
 \tag{8}\label{eq:8}
\]
Indeed \(\alpha\mathcal O\) is in the positive class of \(\mathcal O\), and in the chain
to it all maps except one \(F_p\) cancel in pairs. Thus every such \(F_p\) fixes the
base class. This proves the assertion for all the indicated indices, since the index of
\(a\mathcal O\) is \(Q(a)^2\). Conjugation gives the corresponding left ideal statement.

Thus the only remaining existence problem is \eqref{eq:8} for each fixed
\(p\). In particular no estimate for the size of \(h\) will be needed
in any of the geometric counts.

\subsection{The five-variable circle method}\label{sec:3.2}

Here \(p\) is fixed. No uniformity in the size of a solution is needed. In integral
coordinates put \(F(z)=Q(z_1,\ldots,z_4)-p z_5^2\). It is nonsingular as a quadratic
form and has a nonzero real zero. At every finite place it has an integral zero with
last coordinate one, by the split determinant or \eqref{eq:5}, since \(p\) is split.
Diagonalize \(F\) over the rationals by successive orthogonal complements of vectors of
nonzero value, clearing denominators to give a nonsingular integral matrix \(M\) with
\(F(Mx)=\sum_{i=1}^5 a_i x_i^2\), \(a_i\ne0\). Let \(L=\prod_{\ell\in S}\ell\). For each
prime dividing \(L\det M\) choose one of the indicated local zeros. Choose an integer
vector \(r\) congruent to each modulo \(\ell^{1+v_\ell(\det(LM))}\) by the Chinese
remainder theorem. Then
\[
 G(x)=F(r+LMx)=c+\sum_{i=1}^5 g_i(x_i),\qquad
 g_i(t)=A_i t^2+B_i t,\qquad A_i=L^2 a_i
 \tag{9}\label{eq:9}
\]
has a nonsingular zero in \(\mathbb Z_\ell^5\) for every prime (nonsingularity over
\(\mathbb Q_\ell\)). At the specified primes this follows by the adjugate inverse and
elsewhere by invertibility over \(\mathbb Z_\ell\). An integer zero gives the required
last-coordinate congruences, and we take it with last coordinate of \(r+LMx\) nonzero.

\paragraph{Weighted counting.} Write \(e(u)=\exp(2\pi i u)\). Choose nonnegative smooth
compactly supported weights \(w_i\) positive near the respective coordinates of a real
zero of \(\sum A_i u_i^2\) where the last coordinate of \(LMu\) is nonzero. Such a zero
comes from \(F\) with last coordinate one. Take small enough supports that this linear
coordinate stays away from zero and one partial derivative of the diagonal form stays
away from zero. For \(N\) large count zeros with product weight \(\prod w_i(x_i/N)\) by
integrating
\[
 e(c\theta)\prod_i S_i(\theta),\qquad
 S_i(\theta)=\sum_{n\in\mathbb Z}w_i(n/N)e(\theta g_i(n))
 \tag{10}\label{eq:10}
\]
over the unit circle in \(\theta\). This is just orthogonality. Each fourth moment is
\(O_\epsilon(N^{2+\epsilon})\). For a fixed nonzero difference \(m=g_i(n)-g_i(n')\),
factor it as \((n-n')(A_i(n+n')+B_i)\) to get \(O_\epsilon(N^\epsilon)\) pairs, and the
zero difference gives \(O(N)\) pairs. Square and sum the multiplicities, using
\(O(N^2)\) total pairs.

\paragraph{Minor arcs.}

Set \(\sigma=1/20\). Use disjoint arcs \(|\theta-a/q|\le 2N^{-2+\sigma}\) about reduced
fractions with \(q\le N^\sigma\), with the circle convention. Outside them, pigeonholing
multiples up to \(\lfloor N^{2-\sigma}\rfloor\) gives a reduced approximation with
\(N^\sigma<q\le N^{2-\sigma}\) and \(|\theta-a/q|\le q^{-2}\) (the pigeonhole error is
at most \(1/(q\lfloor N^{2-\sigma}\rfloor)\)). Expanding the square in shifts, and
summing the inner linear progression by a geometric series and partial summation, gives
\[
 |S_i|^2\ll N+\sum_{1\le h\ll N}
        \min(N,\|2A_i h\theta\|_{\mathbb R/\mathbb Z}^{-1})
 \ll N+(1+N/q)(N+q\log(2q)).
 \tag{11}\label{eq:11}
\]
Indeed enlarge the positive multiples \(|2A_i|h\) to all integers in range, and split
into blocks of length \(\lfloor q/2\rfloor\). Within one block their multiples of
\(\theta\) are spaced by at least \(1/(2q)\) by the approximation. The weights and their
translates have bounded suprema and total variation. Taking square roots
in~\eqref{eq:11} gives
\(|S_i|\ll N^{1-\sigma/2}\sqrt{\log(2N)}=o(N^{1-\sigma/4})\)
outside the arcs, and the four other fourth moments with H\"{o}lder give a total \(o(N^3)\).

\paragraph{Major arcs.}

On an arc write \(\beta=\theta-a/q\). Splitting into residues modulo \(q\),
approximating by integrals in progressions, and dropping the lower degree terms from the
slowly varying exponential gives
\[
 \begin{aligned}
 S_i(\theta)&=N q^{-1} C_i(a,q) I_i(N^2\beta)+O(N^{2\sigma}),\\
 C_i(a,q)&=\sum_{t\bmod q}e(a g_i(t)/q),\qquad
 I_i(v)=\int_\mathbb R w_i(u)e(v A_i u^2)\,du .
 \end{aligned}
 \tag{12}\label{eq:12}
\]
In each residue class the sum-integral error is at most the total variation
\(O(1+|\beta|N^2)\), by integrating the difference on successive mesh intervals. The
linear term costs \(O(N^2|\beta|)\) overall. Replace \(e(c\theta)\) by \(e(ca/q)\) at
smaller cost. The total arc length is \(O(N^{-2+3\sigma})\), so the product errors
integrate to \(O(N^{2+5\sigma})=o(N^3)\). After division by \(N^3\) the main term tends
to
\[
 \left(\sum_{q\ge1} B(q)\right)\int_{\mathbb R}\prod_i I_i(v)\,dv,
 \qquad
 B(q)=q^{-5}\sum_{a\bmod q}^{*} e(ca/q)\prod_i C_i(a,q)
 \tag{13}\label{eq:13}
\]
where the star requires coprimality. In fact \(|C_i|^2\le q\gcd(q,2A_i)\) by expanding
in shifts and summing the remaining linear character. Thus \(B(q)\ll q^{-3/2}\). Also
\(I_i(v)\ll(1+|v|)^{-1/2}\) by cutting at \(|u|=|v|^{-1/2}\) for large \(|v|\) and
integrating by parts outside.

The integral is positive. Changing one coordinate to the diagonal form using the
nonvanishing derivative gives a smooth density positive at zero, and the integral is its
value there by Fourier inversion. For this use of inversion one can insert
\(e^{-\pi\eta^2 v^2}\), whose Fourier transform is \(\eta^{-1}e^{-\pi t^2/\eta^2}\) by
the Gaussian integral and differentiation, and let \(\eta\downarrow0\). This also proves
the Fourier uniqueness used below for smooth compactly supported functions.

\paragraph{Local densities.}

By the Chinese remainder theorem \(B\) is multiplicative (the primitive additive
characters factor independently). Grouping all additive characters by their conductor
gives
\[
 \sum_{j=0}^k B(\ell^j)
   =\ell^{-4k}\#\{x\bmod\ell^k:G(x)=0\bmod\ell^k\}.
 \tag{14}\label{eq:14}
\]
Each limit is positive. At a local zero choose one derivative of valuation \(s<\infty\).
Holding the other four coordinates fixed modulo \(\ell^{2s+1}\) at that zero still
permits a solution in the remaining coordinate. Starting with the old coordinate, an
error divisible by \(\ell^j\), \(j\ge2s+1\), is corrected modulo \(\ell^{j+1}\) by a
multiple of \(\ell^{j-s}\), preserving the derivative valuation by Taylor expansion.
This gives the required positive lower density. Absolute convergence makes the product
of the positive local limits positive, since their deviations from one are summable.
This proves existence for large \(N\), with last coordinate nonzero by the supports, and
completes \eqref{eq:8}.

\section{Hecke algebra at the selected primes}\label{sec:4}

Use indices supported away from \(S\). Put \(\mathcal D_n=\{a\in\mathcal O:Q(a)=n\}/\{\pm1\}\), and
\[
 T_n f(z)=n^{-1/2}\sum_{a\in\Gamma\backslash\mathcal D_n} f(az).
 \tag{15}\label{eq:15}
\]
Left cosets correspond exactly to left ideals \(\mathcal Oa\) of index \(n^2\), by
Section~\ref{sec:3} and the equality of positive generator norms. They are finite since
each such lattice contains \(n\mathcal O\), by the local descriptions. Right
multiplication by norm-one units permutes the cosets.

In a product with a first step represented by \(a\) and a second by \(b\), the chain
ends at \(\mathcal O b a\subset\mathcal O a\). Given the intermediate ideal,
multiplication on the right by \(a^{-1}\) recovers the second choice. The coprime chain
is unique for each endpoint by its independent local components.

For a first step \(p\) followed by \(p^j\), \(j\ge1\), the intermediate row line
contains the endpoint rows modulo \(p\). There is one such line unless the endpoint lies
in \(p\mathcal O\), when there are \(p+1\). The extra \(p\) choices on these endpoints
give \(T_{p^{j-1}}\), by dividing by the central \(p\) and using~\eqref{eq:15}. Thus
\[
 T_mT_n=T_{mn}\ ((m,n)=1),\qquad
 T_p^2=T_{p^2}+1,\qquad T_{p^2}^2=T_{p^4}+T_{p^2}+1.
 \tag{16}\label{eq:16}
\]
For the last formula multiply \(T_{p^2}=T_p^2-1\) by \(T_{p^2}\) and use the chain rule
just proved twice. All the primes in \([P,2P]\) are eligible once \(P\) is sufficiently
large.

\section{Uniform return counts near the rotation axis}\label{sec:5}

Take \(z\) in a fixed compact set of lifts covering \(X\), as constructed in
Section~\ref{sec:2.4}. For \(z=x+iy\), conjugate by \(s_z^{-1}\), where \(s_z\) has rows
\((\sqrt y,x/\sqrt y),(0,1/\sqrt y)\). Write the resulting real matrix as the
real-linear map \(w\mapsto u w+v\bar w\) on \(\mathbb C\). Thus the four real
coordinates are \((\Re u,\Im u,\Re v,\Im v)\), and the lattice of conjugated order
elements is a bounded invertible image of a fixed lattice. We will use these coordinates
for several quaternions at once. With \(r_z(g)=d(z,gz)\), direct substitution gives
\[
 \begin{aligned}
 Q(g)&=|u_g|^2-|v_g|^2,\qquad
       \bar g\ \longleftrightarrow\ (\bar u_g,-v_g),\\
 2\cosh r_z(g)&=\|s_z^{-1}g s_z\|_F^2/Q(g),\qquad
 \sinh(r_z(g)/2)=|v_g|/\sqrt{Q(g)}\quad(Q(g)>0).
 \end{aligned}
 \tag{17}\label{eq:17}
\]
Here the real matrix has rows \((\Re(u+v),-\Im(u-v)),(\Im(u+v),\Re(u-v))\). The distance
formula follows by evaluating at \(i\), using \(\cosh d(z,w)=1+|z-w|^2/(2\Im z\Im w)\).
For example the latter follows by real fractional linear invariance and sending the pair
to a vertical geodesic, on which distance is the absolute log height ratio. Such a move
follows by sending \(z\) to \(i\) and rotating in the disk coordinate \((w-i)/(w+i)\).
In particular the normalized matrix and its inverse are bounded at bounded distance.

For \(n=R^2\) a positive integer, count both signs. Uniformly for \(0\le u\le1\) we claim
\[
 M_z(n,u)=\#\{g\in\mathcal O:Q(g)=n,\ r_z(g)\le u\}
        \ll_\epsilon n^\epsilon(1+R^2 u^{2/3}).
 \tag{18}\label{eq:18}
\]
The estimate holds up to any fixed larger radius with a changed constant, using the
argument below for radii bounded below.

\paragraph{A uniform binary estimate.} For positive integers \(d,N\), the number of solutions of
\[
                         X^2+dY^2=N
 \tag{19}\label{eq:19}
\]
is \(O_\epsilon(N^\epsilon)\) uniformly in \(d\). Absorb the square part into \(Y\),
then divide the variables by their gcd, whose square divides \(N\). For squarefree
coefficient \(d'\) and reduced right side \(N'>1\), the new \(Y\) is a unit modulo
\(N'\), so \((X/Y)^2\equiv-d'\pmod{N'}\). At odd prime powers there are at most two such
roots by simple lifting when the prime does not divide \(d'\), and for a dividing prime
there is no lift beyond the first power. At powers of two there are at most four. For
odd roots \(a,b\) the smaller valuation of \(a-b,a+b\) is one, so the roots agree up to
sign modulo the preceding power, and the even case follows from squarefreeness. This
gives \(O(\tau(N'))\) choices.

For a fixed residue ratio, the determinant of two solution vectors is divisible by
\(N'\), with absolute value at most \(N'/\sqrt{d'}\) by rescaling the ellipse to a
circle. They are parallel or perpendicular on that circle, giving at most four
possibilities. The cases \(N'=1\) or original right side zero have at most four
solutions. This proves the estimate by the divisor bound.

\paragraph{The rotation axis.}

Use integer coordinates on the trace-zero lattice \(\mathcal O^0\) and write
\[
             U=\operatorname{trd} g,\qquad W=2g-U,\qquad
             U^2+Q(W)=4n .
 \tag{20}\label{eq:20}
\]
By \eqref{eq:17}, \(|W|\ll R\), and \(W\) lies within \(O(Ru)\) of the line on which
\(v=0\) in the trace-zero space. This line has positive norm form, uniformly bounded
away from zero on unit vectors by compactness. For an exact nonscalar stabilizer the
trace-zero axis is rational
by~\eqref{eq:17} and~\eqref{eq:20}. Let \(s_0\) be the primitive generator of its
intersection with \(\mathcal O^0\). The full order in the plane is
\begin{equation*}
        \mathcal R=\mathcal O\cap\mathbb Q(s_0),\qquad
        \mathbb Z[s_0]\subseteq\mathcal R,\qquad
        s_0^2=-Q(s_0)<0 .
 \tag{O3}\label{eq:O3}
\end{equation*}
Indeed the rational points in \(\mathbb R+\mathbb R s_0\) have
rational coefficients in \(1,s_0\). This plane contains every integral
stabilizer of the lift. The inclusion in~\eqref{eq:O3} can be strict, as a
half-integral generator at an Eisenstein stabilizer illustrates.
Every elliptic stabilizer is covered by this description.
If the axis is irrational, only scalars can fix the lift.

\paragraph{A Dirichlet approximant.}
To count near returns we use the real axis whether or not it is rational.
Let \(\omega\) be its unit direction in the integer coordinates. Put
\(u_*=\max(u,R^{-3})\) and take \(K=\lceil C u_*^{-1/3}\rceil\) with \(C\) a
sufficiently large fixed constant. Normalize the largest coordinate of \(\omega\) to
one, writing the other two as \(\alpha,\beta\). Partition the unit square into \(K^2\)
squares and use the fractional parts of \(j(\alpha,\beta)\), \(0\le j\le K^2\). This
gives an integer vector with leading coordinate \(1\le q\le K^2\) and other entries
within \(1/K\) of \(q\alpha,q\beta\). Divide by the gcd, retaining these bounds for the
new \(q\). Call the primitive vector \(s\). We have \(|s|\asymp q\), \(d=Q(s)\gg q^2\),
and the distance from \(W\) to its span is
\[
        \ll L=R\big(u_*+1/(qK)\big).
 \tag{21}\label{eq:21}
\]
Indeed the angle error is \(O(1/(qK))\), and the fixed \(C\) ensures positivity.
The approximant \(s\) need not agree with an actual generator \(s_0\)
even when one exists. The bounds \(1\le q\le K^2\ll u_*^{-2/3}\)
give
\begin{equation*}
 qL\ll R u_*^{1/3},\qquad
 qL^2\ll R^2\big(q u_*^2+1/(qK^2)\big)
        \ll R^2 u_*^{2/3}.
 \tag{O4}\label{eq:O4}
\end{equation*}

Project \(\mathbb Z^3\) orthogonally off \(s\). This rank-two lattice has covolume
\(1/|s|\) by basis completion and shortest length at least \(1/|s|\) by the integral
cross product. Its area is therefore \(\asymp 1/q\) and its shortest length is \(\gg
1/q\). Hence \eqref{eq:3} gives at most
\[
  \ll 1+q L+q L^2
  \ll 1+R u_*^{1/3}+R^2 u_*^{2/3}
  \ll 1+R^2 u^{2/3}
 \tag{22}\label{eq:22}
\]
projected points, since \(q\le K^2\), \(q\ge1\). For one projected point select one
occurring \(W_0\). All other \(W\)'s differ from \(W_0\) by multiples of \(s\).
Completing a square gives
\[
  (2[W,s])^2+d(2U)^2
    =4\{d(4n-Q(W_0))+[W_0,s]^2\}.
 \tag{23}\label{eq:23}
\]
The entries \(2[W,s]\) and \(2U\) are integral variables in~\eqref{eq:19}, and determine
\(g\) in this fiber since \(d>0\). The right side is a nonnegative integer
\(O(R^2q^2)\ll R^6\). Equations~\eqref{eq:19} and~\eqref{eq:22} prove \eqref{eq:18},
with the original small exponent adjusted.
Indeed a loss with exponent \(\epsilon/3\) on a right side
\(O(n^3)\) costs \(O_\epsilon(n^\epsilon)\), uniformly in the
conductor and discriminant. A zero right side gives a single solution. At any bounded
larger radius use a fixed positive \(s\) and \(L\ll R\). The same proof gives
\(O_\epsilon(n^{1+\epsilon})\) for all elements of norm \(n\) and Euclidean length
\(O(\sqrt n)\).

Equations~\eqref{eq:21}--\eqref{eq:23} require no lower bound on the distance to a
small-discriminant embedding. Both signs were counted. Passing to
the sign quotient halves the sum, with no division by the size of the
point stabilizer.

\section{Right orbits and localized Cauchy--Schwarz}\label{sec:6}

Write \(\mathcal M=\{pq:P\le p<q\le2P,\ p,q\text{ prime}\}\). Let \(w\) vanish outside
\([P^{-b},1]\), with supremum plus total variation at most a fixed constant times
\(P^{b/2}\). We prove for each sign
\[
 \sum_{m\in\mathcal M}
  \left|\sum_{\substack{g\in\mathcal O\\Q(g)=m^2}}
          w(r_z(g))\exp(\pm iT r_z(g))\right|
       \ll_\epsilon P^{6-b+\epsilon}.
 \tag{24}\label{eq:24}
\]
The sign quotient is not taken in~\eqref{eq:24}.

\paragraph{Primitive products.}

The content of a nonzero order element is the gcd of its coordinates in an integral
basis. It is primitive when the content is one. For \(m\in\mathcal M\) and \(g\)
primitive in \(\mathcal O\) of norm \(m^2\), the right ideal \(I_g=\{B\in\mathcal
O:gB\in m\mathcal O\}\) has index \(m^2\). At \(p,q\) its column lines are the kernels
of the rank-one reductions of \(g\), and elsewhere there is no condition. In particular
at a division prime \(m\) and \(g\) are units locally. Choose a generator \(B\) of
positive norm \(m\) by Section~\ref{sec:3}. Then
\[
 A=gB/m\in\mathcal O,\qquad Q(A)=Q(B)=m,\qquad
 g=A\bar B,\qquad r(A,B):=r_z(A B^{-1})=r_z(g).
 \tag{25}\label{eq:25}
\]
Conversely for such a pair producing a primitive \(g\), the ideal \(B\mathcal O\) must
be \(I_g\) by inclusion and index. No integral solutions have been lost.

\paragraph{A canonical generator.} We specify one generator per right orbit. Minimize
the real matrix Frobenius norm of \(B\) in \(B\mathcal O^1\) and break ties by the
lexicographically least four real entries. The minimum is attained by discreteness. It
is \(O(\sqrt m)\), since one can move \(B^{-1}i\) into a fixed compact set by a norm-one
unit acting on the left, and apply \eqref{eq:17} at \(i\) to the inverse. For chosen
\(B\) and \(r(A,B)\le1\) we also have \(\|A\|\ll P\) by~\eqref{eq:17}. Hence we may
require both lengths to be at most a fixed \(C_0 P\), using the real matrix norms.

Within these bounds and \(P^2\le m\le4P^2\), the chosen-generator rule involves only
finitely many polynomial comparisons of bounded degrees, independently of \(P\). Indeed
every competitor \(B\gamma\) of no greater length has \(\|\gamma\|\le\|B^{-1}\|\|B\|\ll
1\). Include all these units in the comparisons, with the same tie rule. This handles
central signs and the compact quotient boundary.

\paragraph{Imprimitive products.} We now allow \emph{every} integer \(m\) in
the interval \(P^2\le m\le4P^2\). Denote by \(S_m\) the sum of \(w(r(A,B))\exp(\pm
iTr(A,B))\) over all pairs of common norm \(m\) with these length and representative
conditions. No primitivity is imposed.

For \(m\in\mathcal M\) an imprimitive \(g\) has content \(h>1\) dividing \(m\), since
\(h^2\mid Q(g)\). At any prime dividing \(h\) all lines work in the kernel test, giving
at most \(\prod_{\ell\mid h}(\ell+1)\ll h\) possible right ideals for \(B\), and \(A\)
is then forced. At the other primes dividing \(m\) just one line works.
For \(m=pq\) and \(Q(g)=m^2\), we obtain the following numbers of
choices for \(B\mathcal O_\ell\) in~\eqref{eq:25}.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Place & Condition on the right ideal & Choices \\
\midrule
\(\ell\mid D_0\) & \(m,g,A,B\) are units locally & \(1\) \\
Other \(\ell\nmid m\) & The ideal is the full order & \(1\) \\
\(\ell\mid m,\ g\notin\ell\mathcal O\) & The column line is \(\ker(g\bmod\ell)\) & \(1\) \\
\(\ell\mid m,\ g\in\ell\mathcal O\) & Every column line works & \(\ell+1\) \\
\bottomrule
\end{tabular}
\end{center}
For example \(g=m\) admits \((p+1)(q+1)\) choices. Keeping one
factorization for such a product would lose its multiplicity. By \eqref{eq:18} on
\(g/h\), the original and replacement imprimitive contributions together before the
weight are bounded per \(m\) by
\[
             \ll_\epsilon P^\epsilon
                    \sum_{h\mid m,\ h>1} h(m/h)^2
             \ll_\epsilon P^{3+\epsilon}.
 \tag{26}\label{eq:26}
\]
Thus the total weighted error is \(O_\epsilon(P^{5+b/2+\epsilon})\).

\paragraph{Counting boxes before Cauchy--Schwarz.}

Choose \(|c_m|\le1\) giving \(\sum_{m\in\mathcal M}|S_m|=\sum_m c_m S_m\), with
\(c_m=0\) off \(\mathcal M\). Put \(d=B-A\), and partition its four fixed integer
coordinates into half-open boxes \(E\) of side \(V\). For fixed \(A\), write \(Z(A,E)\)
for the sum over \(B\) contributing at \(m=Q(A)\) with \(B-A\in E\), omitting \(c_m\).

For every \(A\) there are \(O((P/V)^3)\) possible boxes. Indeed all these boxes
translated by \(A\) lie in a ball of radius \(O(P)\) and a band \(|Q(B)-Q(A)|\ll PV\).
In this band \(|\nabla Q|\gg P\) by nonsingularity and \(Q(A)\asymp P^2\). Slice in a
coordinate with partial derivative \(\gg P\) in magnitude, using the union of the four
choices. Each slice has length \(O(V)\) by monotonicity on at most two pieces for a
quadratic. Dividing the band volume by \(V^4\) gives the claim.

Write the weighted sum as \(\sum_{A,E}c_{Q(A)}Z(A,E)\), using only boxes meeting an
allowed pair when estimating the number of indices. Consequently
\[
 \left(\sum_{m\in\mathcal M}|S_m|\right)^2
       \ll P^7 V^{-3}\,\mathcal B,\qquad
 \mathcal B=\sum_{A,E}|Z(A,E)|^2 ,
 \tag{27}\label{eq:27}
\]
where \(A\) runs over the whole allowed length and norm range. This is Cauchy--Schwarz
over \(A,E\), using \(O(P^4)\) choices for \(A\) and bounding the sum of
\(|c_{Q(A)}|^2\) by the number of indices. Only the nonnegative second moment has been
enlarged. In particular all prime restrictions are gone before differencing.

The coefficient depends only on the outer index \(A\).
The enlarged moment even permits norms divisible by primes of \(D_0\).
The pairs are defined directly in \(\mathcal O\), so no new line count
or prime-dependent coefficient is introduced.

In the expansion put \(B=A+d,\ C=B+v\), where \(d,d+v\) belong to the same box. The
weight is \(w(r(A,B))\overline{w(r(A,C))}\), and the phase divided by \(\pm T\) is
\(r(A,B)-r(A,C)\). We have \(|d|\ll P,\ |v|\ll V\). The diagonal \(v=0\) costs
\(O_\epsilon(P^{6+b+\epsilon})\) by the last count of Section~\ref{sec:5}, summed over
\(A\). The support excludes \(d=0\) and \(d+v=0\). For \(v\ne0\) the two differences are
independent. Otherwise the polynomial \(Q(A+t d)-Q(A)\) has three distinct roots,
impossible since \(Q(d)\ne0\) by division. Our target for~\eqref{eq:27} is
\[
                      \mathcal B\ll_\epsilon P^5 V^3 P^{-2b+\epsilon}.
 \tag{28}\label{eq:28}
\]
Here \(P^5 V^3=P^{6.2}\), leaving room for the diagonal. In \eqref{eq:27} the box count
and \(V^3\) cancel.

Without localization both differences could have length \(P\),
and their two normals could give a lattice of covolume of order
\(P^2\) with both successive minima of order \(P\). The restriction
\(|v|\ll V\) creates room for a shift shorter than \(P\).

\section{The common-shift lattice and exceptional differences}\label{sec:7}

Work first in a fixed \(\mathbb Z^4\) basis of the order, with \(G\) the nonsingular
symmetric integral matrix of \(2[\ ,\ ]\). For fixed independent \(d,v\) the two
equalities of norms are precisely
\[
 2[A,d]=-Q(d),\qquad 2[A+d,v]=-Q(v).
 \tag{29}\label{eq:29}
\]
Thus all possible \(A\)'s form, if nonempty before cutoffs, a translate of
\[
 \Lambda_{d,v}=\{u\in\mathbb Z^4:u^tGd=u^tGv=0\}.
 \tag{30}\label{eq:30}
\]
Let \(W=\mathbb Z^4\cap\operatorname{span}_{\mathbb R}(d,v)\), and write
\(\Delta=\operatorname{covol}(W)\), \(s=\min_{w\in W\setminus\{0\}}|w|\),
\(t=\min_{u\in\Lambda_{d,v}\setminus\{0\}}|u|\). Then
\[
 \begin{aligned}
 \operatorname{covol}(\Lambda_{d,v})
   &=\frac{|Gd\wedge Gv|}
      {\gcd_{i<j}|(Gd)_i(Gv)_j-(Gd)_j(Gv)_i|}
      \asymp\Delta\le |d\wedge v|\ll PV,\\
 \#\{A\text{ in (29)}: |A|\ll P\}
   &\ll 1+P/t+P^2/\Delta .
 \end{aligned}
 \tag{31}\label{eq:31}
\]
Here the gcd ignores zero minors. Replacing it by one could
overestimate the covolume and hence underestimate the number of samples. The first
identity uses the orthogonal lattice formula of Section~\ref{sec:2} and the index of two
vectors in their saturated plane. That index is the gcd of the minors by the integer row
and column reduction there. The saturation of \(GW\) contains \(GW\) with index bounded
in terms of \(G\), since multiplication by \(|\det G|\) carries it back into \(GW\) by
the adjugate. The second estimate is \eqref{eq:3}.

The following count is for the full ball in~\eqref{eq:31}, and allows any fixed
enlargement of it. We call a pair exceptional if
\[
          \Delta<PV P^{-\kappa}\quad\text{or}\quad t<P^{0.66}.
 \tag{32}\label{eq:32}
\]
We prove that the total number of triples is \(O_\epsilon(P^5 V^3 P^\epsilon)\) and the
number over exceptional pairs is
\[
                    O_\epsilon(P^5 V^3 P^{-\kappa+\epsilon}).
 \tag{33}\label{eq:33}
\]
It is important to count the lattice points over the pairs, since a small proportion of
pairs alone would not give \eqref{eq:33}.

\paragraph{Small covolume.}

First sum the term \(P^2/\Delta\), which absorbs the constant in~\eqref{eq:31}. Bin
\(\Delta,s\) dyadically, using the same symbols for scales. The number of possible
saturated planes is \(O(\Delta^3s^2)\). In fact choose a shortest vector in \(O(s^4)\)
ways. The reduced completion of Section~\ref{sec:2} is in a cylinder of parallel length
\(O(s)\) and three perpendicular radii \(O(\Delta/s)\). Counting unit cubes meeting this
cylinder gives \(O(s(\Delta/s)^3)\), since \(s\ge1\) and \(\Delta/s\gg s\). We have
\(s\ll V\), and the second minimum is \(O(P)\) by independence, giving \(\Delta/s\ll
P\). Equation~\eqref{eq:3} gives \(O(V/s+V^2/\Delta)\) choices for \(v\ne0\) and
\(O(P^2/\Delta)\) choices for \(d\). Thus per bin the total for this term is
\[
 \ll \Delta^3s^2\left(\frac V s+\frac{V^2}{\Delta}\right)
                   \frac{P^2}{\Delta}\frac{P^2}{\Delta}
     =P^4(Vs\Delta+V^2s^2).
 \tag{34}\label{eq:34}
\]
This is \(\ll P^5 V^3\) and gains \(P^{-\kappa}\) for small \(\Delta\), since the second
term has relative size \(O(V/P)\).

\paragraph{Short first minimum.}

To control the other term and short \(t\), we claim for \(1\le U\ll P^{0.7}\)
\[
 \#\{(d,v): t\asymp U,\ |d|\ll P,\ 0<|v|\ll V\}
              \ll P^3 V^3 U^2
 \tag{35}\label{eq:35}
\]
for independent pairs. Count also a shortest vector \(u\) in~\eqref{eq:30}, primitive in
\(\mathbb Z^4\), of length comparable to \(U\). The normal \(Gu\) divided by its content
has length comparable to \(U\), since the content divides \(|\det G|\) by primitivity.
Its hyperplane lattice has covolume comparable to \(U\) and last minimum \(O(U)\) by
Section~\ref{sec:2}, as all minima are at least one. Thus there are \(O(P^3/U)\) choices
for \(d\).

The number of pairs \(u,v\) with \(u^tGv=0\) is \(O(U^3V^3)\). If \(U\le V\) count \(v\)
by the same hyperplane argument after \(O(U^4)\) choices for \(u\). If \(U>V\), write
\(v\) as a positive multiple of a primitive \(v_0\) of dyadic length \(R\ll V\). There
are \(O(R^4)\) choices, \(O(V/R)\) multiples, and \(O(U^3/R)\) choices for \(u\). Sum
the resulting geometric series. This proves~\eqref{eq:35}.

By \eqref{eq:31}, \(t\ll\sqrt{PV}=P^{0.7}\) up to constants. Thus \eqref{eq:35} times
\(P/U\) totals \(\ll P^4V^3 P^{0.7}\) over the dyadic ranges. For \(\Delta\ge PV
P^{-\kappa}\) and \(U\ll P^{0.66}\), \eqref{eq:35} times \(P^2/\Delta\) is at most
\[
          \ll P^5 V^3\,P^{1.32-1.4+\kappa}.
 \tag{36}\label{eq:36}
\]
Together with \eqref{eq:34} and logarithmic losses these prove \eqref{eq:33} and the
total count. On all nonexceptional pairs the covering radius and the diameter of a
reduced fundamental parallelogram are
\[
                \ll \Delta/t\ll P^{0.74}.
 \tag{37}\label{eq:37}
\]
No congruence or primitivity restriction remains on a point of the affine lattice in~\eqref{eq:29}.

The two counts serve different purposes. A small covolume gives
many points even on a well-shaped lattice. A very short first minimum
can concentrate the points in a single row. The following table collects
the powers of \(P\), suppressing constants and arbitrarily small losses.
The last two rows anticipate the shift in Section~\ref{sec:8.2}.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Exponent or upper bound \\
\midrule
Outer pairs \((A,E)\) & \(7-3(2/5)=5.8\) \\
Off-diagonal triples in enlarged balls & \(5+3(2/5)=6.2\) \\
Triples with \(B=C\) & \(6\) \\
Plane covolume & \(1.4\) \\
Covering radius outside~\eqref{eq:32} & \(1.4-0.66=0.74\) \\
Scale of the vector to be approximated & \(0.774\) \\
Block length times shift size & \(0.22+0.774=0.994\) \\
\bottomrule
\end{tabular}
\end{center}
The first two exponents sum to \(12\). A gain in the triple sum
therefore survives the square root in~\eqref{eq:27}.

\section{Detecting a nonzero high derivative}\label{sec:8}

Use the real coordinates of~\eqref{eq:17} after conjugation at \(z\). In this section
symbols for order elements in real expressions denote their images under this map. Use
normalized variables
\[
     a=A/P,\qquad x=d/P,\qquad y=v/V,\qquad \rho=V/P=P^{-0.6}.
 \tag{38}\label{eq:38}
\]
The symbols \(x,y\) now denote four-vectors. They and \(a\) are bounded on all triples
under consideration. Put \(J=\operatorname{diag}(1,1,-1,-1)\), so \([a,x]=a^tJx\).
Equation~\eqref{eq:29} becomes
\[
         [a,x]=-Q(x)/2,\qquad
         [a,y]=-[x,y]-\rho Q(y)/2.
 \tag{39}\label{eq:39}
\]
Define the polynomial vector \(U=U(x,y)\) by
\[
       U\cdot w=\det(Jx,Jy,e_4,w),\qquad
       \mathcal D=U\cdot\nabla_a ,
 \tag{40}\label{eq:40}
\]
where \(e_4\) is the fourth coordinate vector. By construction \(U\) lies in the
direction plane of~\eqref{eq:39}, is bounded, and may vanish for some pairs. The
following argument accounts for those pairs also.

For vectors in complex coordinates set
\[
 \begin{aligned}
 L(a,x)&=v_a u_x-u_a v_x,\qquad R(a,x)=|L(a,x)|^2,\\
 W(a,x)&=R(a,x)(Q(a)^2+R(a,x)),\\
 F(a,x)&=2\operatorname{arsinh}\big(\sqrt{R(a,x)}/Q(a)\big).
 \end{aligned}
 \tag{41}\label{eq:41}
\]
At positive common norm the two distances in the phase are \(F(a,x)\) and \(F(a,x+\rho
y)\), since the antilinear component of \(a\overline{(a+x)}\) is \(L(a,x)\). We use
\eqref{eq:41} also as a smooth extension off the constraints where \(Q(a)>0,\ R>0\). In
particular the denominator \(Q(a)\) is the same at the two endpoints. No equality of
norms is required at the intermediate arguments \(x+\theta\rho y\) of this extension.

Let \(\partial_y\) differentiate the second argument in direction \(y\), holding all
directional vectors fixed. Then
\[
 \begin{aligned}
 \mathcal D^j\partial_y F(a,x)&=N_j(a,x,y)/W(a,x)^{j+1/2},\\
 N_0&=2\Re(\overline{L(a,x)}L(a,y)),\\
 N_{j+1}&=W\,\mathcal D N_j-(j+1/2)(\mathcal D W)N_j .
 \end{aligned}
 \tag{42}\label{eq:42}
\]
This follows by one differentiation of~\eqref{eq:41} and induction. The degree of \(W\)
is eight, and \(\mathcal D\) increases total degree by at most one. Thus \(N=N_{25}\)
has degree at most \(4+9\cdot25=229\).

We need that \(N\) is genuinely nonzero on the limiting constraints \eqref{eq:39} with
\(\rho=0\). In the real coordinate order of~\eqref{eq:17}, use the line
\[
     x=(0,0,2,0),\qquad y=(1,0,2,0),\qquad
     a=(2,t,-1,0),\qquad t\in\mathbb R.
 \tag{43}\label{eq:43}
\]
Here \eqref{eq:39} holds at \(\rho=0\) for every \(t\), \(U\) is a nonzero multiple of
\(e_2\), \(Q(a)=3+t^2\), \(L(a,x)=-2(2+it)\), \(L(a,y)=-1-2(2+it)\). The function
\(N_0/\sqrt W\) on this line is positive at zero, smooth on the real line and tends to
zero at infinity by these formulas. It cannot be a polynomial. Its 25th derivative
therefore cannot vanish identically, proving the assertion.

\subsection{Six minors and a ten-dimensional volume bound}\label{sec:8.1}

Among triples on nonexceptional pairs in the bounded ranges of Section~\ref{sec:7}, with
\eqref{eq:39}, the number satisfying \(|N|\le P^{-0.001}\) is
\[
               \ll P^5 V^3\,P^{\kappa-0.001/687}.
 \tag{44}\label{eq:44}
\]
Here and below the coordinates used for the test may depend on \(z\). We supply the
passage from a continuous polynomial estimate to the affine integral lattices.

Take the largest absolute two-column minor of the matrix with rows \((Jx)^t,(Jy)^t\),
breaking ties in a fixed order, and write \(h\) for this signed minor. It is nonzero by
independence. Use the other two coordinates \(a'\) of \(a\) as free variables. Solving
\eqref{eq:39} for the remaining coordinates gives numerators of degree at most three in
\((x,y,a')\) over the degree-two denominator \(h\), for fixed \(\rho\). After
substitution
\[
             B_h(x,y,a',\rho)=h^{229}N(a,x,y)
 \tag{45}\label{eq:45}
\]
is a polynomial of degree at most 687 in the ten variables for each \(\rho\), with
coefficients polynomial in \(\rho\). For \emph{each} of the six possible choices,
\(B_h(\cdot,0)\) is a nonzero polynomial. In fact start at a point of~\eqref{eq:43} with
\(N\ne0\), solve using any nonzero minor there, and perturb \(x,y\) slightly keeping the
two free coordinates in that chart fixed. Any prescribed minor can be made nonzero in
the perturbation since it is a nonzero polynomial in \(x,y\). Continuity preserves
\(N\ne0\), and the perturbed point can then be written in the prescribed chart. This
argument only proves nonidentity of the polynomial, so the prescribed minor need not be
largest at that example.

For a fixed nonzero polynomial of degree at most 687, the set in a fixed bounded box
where its absolute value is at most \(\eta\) has volume \(O(\eta^{1/687})\) for
\(0<\eta\le1\). Indeed for positive actual degree choose a unit direction where its
highest homogeneous part is nonzero. On parallel lines the leading coefficient is the
same nonzero constant. Factoring into complex linear factors shows each such point is
within \(O(\eta^{1/\deg})\) of a root in the line parameter. Integrate the length bound
over the transverse projection. Nonzero constants satisfy the bound as well.

For each fixed minor choice, center at \((x,y)\) the product of fundamental
parallelepipeds for the two scaled order lattices. Use a fixed basis transported
by~\eqref{eq:17} and the scalings in~\eqref{eq:38}, giving product volume \(\asymp
P^{-4}V^{-4}\) and respective diameters \(O(P^{-1}),O(V^{-1})\).

For each fixed \(x,y\) take one reduced basis as in~\eqref{eq:37}, apply \eqref{eq:17}
and the scaling by \(1/P\), and center translates of its fundamental parallelogram at
the samples of~\eqref{eq:29}. Project these translates onto \(a'\). The area factor of
this projection on the direction plane is the absolute chosen minor divided by the
square root of the sum of squares of all minors. Indeed form a four-row matrix by
appending to the two constraint rows the coordinate rows selecting \(a'\). Its absolute
determinant is \(|h|\) by expansion. In an orthonormal basis adapted to the row plane
and its orthogonal complement the determinant factors into the area of the row pair and
the area factor of the projection on the complement. The row area is the Euclidean
length of their wedge.
Since we chose the largest of six absolute minors, the
\emph{projection factor} is at least \(1/\sqrt6\). By \eqref{eq:31}, \eqref{eq:32},
\eqref{eq:37} and bounded coordinate changes, the projected cells are disjoint up to
boundaries, with area \(\gg PV P^{-\kappa}/P^2\) and diameter \(O(P^{-0.26})\).

For the product cell keep that last parallelogram fixed as \(x,y\) vary within their
cells. The cells belonging to distinct pairs stay disjoint in the first eight
coordinates. Each ten-dimensional cell therefore has volume
\[
                   \gg (P^5 V^3)^{-1} P^{-\kappa}.
 \tag{46}\label{eq:46}
\]
In particular each cell has volume \(\gg P^{-6.2-\kappa}\).
At its center a small sample gives \(|B_h(\cdot,\rho)|\ll P^{-0.001}\) by boundedness of
\(h\). On the entire cell \(|B_h(\cdot,0)|\ll P^{-0.001}\) as well, by the bounded
derivatives of the \emph{cleared polynomial}, \eqref{eq:38} and the cell diameters. All
cells lie in a fixed box. The polynomial volume bound and~\eqref{eq:46}, summed over six
choices, prove \eqref{eq:44}. In particular there is no uniform nonvanishing assumption
about a derivative at an arbitrary CM point.

All cell widths decay faster than \(P^{-0.001}\). Working with the
polynomial after clearing denominators avoids differentiating an inverse
coordinate map near a singular minor.

\subsection{A single lattice shift and the twenty-fifth derivative}\label{sec:8.2}

On a nonexceptional pair use \eqref{eq:37} in the conjugated coordinates to choose a
vector \(\nu\) of~\eqref{eq:30} with
\[
            \nu=P^{0.774} U+O(P^{0.74}),\qquad
            U'=P^{-0.774}\nu=U+O(P^{-0.034}).
 \tag{47}\label{eq:47}
\]
We regard \(\nu\) both as an order element and in its real coordinates. The target lies
in the real direction plane. If the chosen \(\nu\) is zero, then \(|U|\ll P^{-0.034}\),
so all bounded samples have \(|N|\ll |U|^{25}<P^{-0.001}\) by~\eqref{eq:42}, since
\(\mathcal D\) differentiates only \(a\). These are covered by~\eqref{eq:44}.

Otherwise partition the affine lattice into cosets of \(\mathbb Z\nu\), then each coset
into consecutive disjoint blocks of \(H\) samples. Keep the full blocks meeting the
support. All their samples lie in a fixed enlarged ball, since \(H|\nu|\ll P^{0.994}\).
Thus the total number of samples of these full blocks is
\(O_\epsilon(P^5V^3P^\epsilon)\) by Section~\ref{sec:7}.

Blocks with no supported sample having \(|N|>P^{-0.001}\) cost at most the bound
\eqref{eq:44} times \(O(P^b)\), counting only the supported samples. For every other
block use one such good sample \(a_0\) as origin, and parametrize its real interval by
\[
        a(s)=a_0+P^{-0.226}s U',\qquad
        f(s)=\pm T\big(F(a(s),x)-F(a(s),x+\rho y)\big),
        \qquad |s|\le H .
 \tag{48}\label{eq:48}
\]
The integer origin shift does not change the sampling. The norm equalities hold on the
whole line. The variation of \(a\) from \(a_0\) is \(O(P^{-0.006})\), so \(Q(a)\) lies
in \([1/2,5]\) on the block for large \(P\). At the good sample \(R(a_0,x)\gg P^{-2b}\)
by the cutoff and~\eqref{eq:41}. Consequently
\[
 R(a(s),x+\theta\rho y)\gg P^{-2b}\qquad (0\le\theta\le1)
 \tag{49}\label{eq:49}
\]
on the block by bounded first derivatives of the polynomial \(R\).

\paragraph{Stability of the derivative.}
The two distances are close, so an order-one estimate for
the derivative of their difference would miss the relevant scale.
To retain the separation factor
\(\rho\), we differentiate the extension in~\eqref{eq:41} between the two
endpoints. With \(D'=U'\cdot\nabla_a\), the fundamental theorem of calculus gives
\[
 f^{(25)}(s)=\mp T\, P^{-25(0.226)}\rho
      \int_0^1 (D')^{25}\partial_y F(a(s),x+\theta\rho y)\,d\theta .
 \tag{50}\label{eq:50}
\]
All vectors \(U,U',y\) are held fixed while taking these derivatives. Replacing \(U\) by
an independent vector \(u\) in~\eqref{eq:42} leaves the numerator a fixed polynomial in
all the arguments. On bounded sets with \eqref{eq:49} and \(Q(a)\ge1/2\), the
denominator base \(W\) lies between \(cP^{-2b}\) and a constant. The expression after 25
derivatives has size \(O(P^{51b})\) and its first derivatives in \(a,x,u\) are
\(O(P^{53b})\) by~\eqref{eq:42}.

Along the straight comparison to \((a_0,x,U)\) the same bounds hold by~\eqref{eq:49} and
its proof. Thus the integral differs from \(N(a_0,x,y)/W(a_0,x)^{25+1/2}\) by
\(O(P^{-0.006+53b})\). The reference magnitude is \(\gg P^{-0.001}\).
The three perturbations cost at most a constant times
\(P^{53b}(P^{-0.034}+P^{-0.006}+P^{-0.6})\), below the detection
threshold. The full scale in~\eqref{eq:50} is
\begin{equation*}
 TP^{-25(1-0.774)}P^{-0.6}=P^{-0.25-\xi}.
 \tag{O5}\label{eq:O5}
\end{equation*}
Using \(6-\xi-25(0.226)-0.6=-0.25-\xi\) now gives, on the entire
block for sufficiently large \(P\),
\[
                        P^{-0.27}\le |f^{(25)}(s)|\le P^{-0.24}.
 \tag{51}\label{eq:51}
\]
We compare the derivatives in~\eqref{eq:50} on the full block, keeping
the oscillatory exponential unchanged. A single good supported sample
suffices for this comparison.

\section{Weyl differencing and the cancellation estimate}\label{sec:9}

\paragraph{Variation of the weight.}

For each block treated by~\eqref{eq:51}, all changes in the indicator conditions occur
at a bounded number of places, allowing isolated points. In fact the box comparison
depends on \(d,d+v\) only. The common norm interval, length tests, and the two
representative tests of Section~\ref{sec:6} are Boolean combinations of a fixed number
of bounded-degree polynomial signs in the line parameter. The two squared hyperbolic
half-sines are rational functions \(R/Q(a)^2\) by~\eqref{eq:41}, with positive
denominators on the block. Thus the distance cutoffs have the same property, and the
distances are piecewise monotone on a bounded number of intervals by differentiating
those rational functions. Identically zero polynomials give constant tests.

It follows that on the integer block the product weight including all indicators has
supremum plus variation \(O(P^b)\), by the variation bound on \(w\). Summation by parts
costs this factor times the largest absolute unweighted sum on a subinterval. Indeed
writing each partial sum as a prefix sum gives this by telescoping the successive weight
differences.

\paragraph{A second derivative estimate.} We measure phase in radians. On an interval of
length at most \(H\), if \(g\) is twice continuously differentiable and \(0<\lambda\le
|g''|\le L\), with \(\lambda<1\), then
\[
                \left|\sum_n e^{i g(n)}\right|
                  \ll (HL+1)\lambda^{-1/2}.
 \tag{52}\label{eq:52}
\]
The derivative is monotone. Remove the pieces where \(g'\) is within \(\sqrt\lambda\) of
\(2\pi\mathbb Z\). There are \(O(HL+1)\) pieces of length at most \(2/\sqrt\lambda\). On
a remaining interval the increments \(g(n+1)-g(n)\) between adjacent integers are
monotone in one gap. The reciprocal \(1/(e^{iv}-1)\) on the gap has supremum and total
variation \(O(\lambda^{-1/2})\) by its cotangent expression. Sum the consecutive
differences of the exponentials against these reciprocals by parts, paying also one
endpoint. This proves~\eqref{eq:52}.

\paragraph{Twenty-three differences.}

For a complex sequence supported on at most \(H+1\) consecutive integers with
\(|z_n|\le1\), extend by zero and let \(1\le J_0\le H\) be integral. Then
\[
 \left|H^{-1}\sum_n z_n\right|^2\ll J_0^{-1}+
   \max_{1\le h\le J_0}\left|H^{-1}\sum_n z_{n+h}\overline{z_n}\right|.
 \tag{53}\label{eq:53}
\]
Indeed write \(J_0\sum z_n=\sum_n\sum_{j=1}^{J_0}z_{n+j}\), use Cauchy--Schwarz on the
at most \(H+J_0+1\) outer indices and expand.

Take \(J_0=\lfloor P^{0.003}\rfloor\). Apply this to the phase of~\eqref{eq:48} on any
subinterval, with 23 successive forward differences. All intersections of the shifted
intervals are intervals. On a nonempty intersection the final second derivative is the
integral of \(f^{(25)}\) over the 23-dimensional step box, since all intermediate real
arguments are in the original interval. The integrand has constant sign
by~\eqref{eq:51}. Thus the lower and upper bounds and the resulting estimate
from~\eqref{eq:52}, normalized by \(H\), are
\[
 \begin{aligned}
 \lambda&=P^{-0.27},\qquad L=P^{-0.24}J_0^{23}\le P^{-0.171},\\
 (L+H^{-1})\lambda^{-1/2}
   &\ll (P^{-0.171}+P^{-0.22})P^{0.135}\ll P^{-0.036}.
 \end{aligned}
 \tag{54}\label{eq:54}
\]
Using \eqref{eq:53} backwards replaces a saving exponent \(\alpha\) by
\(\min(0.003,\alpha)/2\) at each step. After 23 steps the saving exponent on the
original normalized sums is
\begin{equation*}
 \frac{0.003}{2^{23}}=\frac{3}{8388608000}>10^{-10}.
 \tag{O6}\label{eq:O6}
\end{equation*}
Empty intersections contribute zero. Thus on every block with a good sample the weighted
sum is \(O(H P^{-10^{-10}+b})\).

The enlargement to complete blocks avoids a loss at the endpoints.
When there is no good supported sample we charge only supported samples
to~\eqref{eq:44}. No Weyl difference is taken across a prime restriction, a gcd
test or an arbitrary choice of unit representative.

Combining this with the full-block count, \eqref{eq:33}, \eqref{eq:44} and the diagonal gives
\[
 \mathcal B\ll_\epsilon
 P^{6+b+\epsilon}
 +P^5V^3 P^{b+\epsilon}
       \big(P^{-\kappa}+P^{\kappa-0.001/687}+P^{-10^{-10}}\big)
       \ll_\epsilon P^5V^3 P^{-2b+\epsilon}.
 \tag{55}\label{eq:55}
\]
Including the diagonal, the gains before weight variation are
\(0.2\), \(\kappa\), \(0.001/687-\kappa\) and \(10^{-10}\).
Each exceeds \(3b\), which pays for the two weights and leaves \(2b\)
before undoing Cauchy--Schwarz. This proves~\eqref{eq:28}, and~\eqref{eq:27} gives the
bound \(P^{6-b+\epsilon}\) after taking a square root. The error in~\eqref{eq:26} is
smaller. We have proved \eqref{eq:24}.

\section{The radial operator and compact unfolding}\label{sec:10}

\paragraph{The radial transform.} The hyperbolic area is \(d\mu=dx\,dy/y^2\). Given a
smooth compactly supported radial kernel \(f(r)\) on the plane, put
\[
 g_f(u)=\sqrt2\int_{|u|}^\infty
      \frac{f(r)\sinh r}{\sqrt{\cosh r-\cosh u}}\,dr,\qquad
 h_f(t)=\int_\mathbb R g_f(u)e^{itu}\,du .
 \tag{56}\label{eq:56}
\]
Plane convolution acts by \(h_f(t)\) on a smooth eigenfunction of eigenvalue
\(1/4+t^2\). Indeed the metric in polar coordinates is \(dr^2+\sinh^2r\,d\theta^2\),
obtained from the disk metric \(4|dw|^2/(1-|w|^2)^2\) by \(|w|=\tanh(r/2)\). Averaging
the Laplacian in the angle gives the circular mean equation
\[
       M''+\coth r\,M'+(1/4+t^2)M=0,\qquad
       M(0)=\phi(z),\quad M'(0)=0 .
 \tag{57}\label{eq:57}
\]
The difference of two solutions with these data is zero near the origin. Integrating
twice with the divergence factor \(\sinh r\) bounds its supremum on \([0,r]\) by
\(O_t(r^2)\) times itself. Ordinary uniqueness away from zero finishes the argument.
Thus the scalar can be computed at \(i\) using the eigenfunction \(y^{1/2+it}\) of
\(-y^2(\partial_x^2+\partial_y^2)\). Put \(y=e^u\) and use \(\cosh d(i,x+iy)=\cosh
u+x^2/(2e^u)\), changing the two half-lines in \(x\) to \(r\). This gives~\eqref{eq:56}.

For each even smooth compactly supported \(g\) the inverse is
\[
 f(r)=-\frac1{\pi\sqrt2}\int_r^\infty
                \frac{g'(u)}{\sqrt{\cosh u-\cosh r}}\,du .
 \tag{58}\label{eq:58}
\]
In variables \(v=\cosh u,\ w=\cosh r\) the integral transform apart from constants is
\(Aq(v)=\int_v^\infty q(w)(w-v)^{-1/2}dw\). Its square is \(\pi\int_v^\infty q(w)dw\),
by interchanging the two integrals and using \(\int_v^w ((w-s)(s-v))^{-1/2}ds=\pi\) by
the sine substitution. It commutes with differentiation by translating the lower
endpoint, giving \eqref{eq:58} and injectivity. Smoothness up to \(v=1\) of
\(g(\operatorname{arcosh}v)\) follows by even Taylor expansion to arbitrary order, since
\((\operatorname{arcosh}v)^2\) is smooth there by inversion of the power series for
\(\cosh\sqrt x\). This proves smooth radial inversion, preserving support radii.

\paragraph{A positive operator.}

Choose a real even nonnegative smooth function \(p_0\) of integral one supported in
\((-1/4,1/4)\), and take \(g_f(u)=2p_0(u)\cos(Tu)\). Then \(h_f(T)=1+O_A(T^{-A})\) for
every \(A>0\), by integration by parts. The plane kernel \(k\) of convolution twice with
\(f\) is real, smooth, radial and supported on \(r\le1/2\) by invariance and the
triangle inequality. Testing all real \(t\) and using the Fourier uniqueness in
Section~\ref{sec:3} shows that \(g_k=g_f*g_f\). Expanding the exponentials gives
\[
       g_k(u)=2p_1(u)\cos(Tu)+E_T(u),\qquad
       p_1=p_0*p_0,\qquad \|E_T\|_{C^j}\ll_{j,A}T^{-A}.
 \tag{59}\label{eq:59}
\]
The mixed-sign terms have linear frequency \(2T\) in the integration variable and allow
arbitrary integration by parts even after fixed differentiation. The error is even.

\paragraph{Kernel estimates.} We need the estimates
\[
 \begin{aligned}
 |k(r)|&\ll\min(T,\sqrt{T/r}) &&(0\le r\le1),\\
 k(r)&=\sqrt T\sum_{\pm} w_\pm(r)e^{\pm iTr}+O(r^{-1})
             &&(T^{-1}\le r\le1),\\
 |w_\pm(r)|&\ll r^{-1/2},\qquad |w_\pm'(r)|\ll r^{-3/2}
             &&(0<r\le1).
 \end{aligned}
 \tag{60}\label{eq:60}
\]
At zero use \(T\). To derive these from~\eqref{eq:58}, the even error contributes
\(O_A(T^{-A})\) since its derivative is \(O_A(uT^{-A})\), and the term from \(p_1'\) is
\(O(1)\) for the same reason without the decaying factor. For the remaining part at
\(r>0\), put \(s=u-r\) and
\[
             q_r(s)=p_1(r+s)\sqrt{\frac{s}{\cosh(r+s)-\cosh r}},
      \qquad q_r(0)=p_1(r)/\sqrt{\sinh r}.
 \tag{61}\label{eq:61}
\]
The quotient in the denominator after division by \(s\) is the mean of \(\sinh\) on
\([r,r+s]\). Thus \(|q_r^{(j)}(s)|\ll(r+s)^{-1/2-j}\) for \(j=0,1\) on the support.

Replace \(q_r(s)\) by \(q_r(0)\) in the integrals over \(s>0\) against \(s^{-1/2} e^{\pm
iTs}\). The derivative of \(s^{-1/2}(q_r(s)-q_r(0))\) has absolute integral \(O(1/r)\),
by using the first derivative bound up to \(s=r\) and both bounds beyond. Boundary
values vanish, so one integration by parts gives \(O(1/(Tr))\) before the outside factor
\(T\). The constant integral is a fixed multiple of \(T^{-1/2}\) by scaling, convergent
at infinity by parts. This proves the expansion with \(w_\pm\) constant multiples of
\(q_r(0)\), giving also the two bounds there and the first estimate for \(r\ge T^{-1}\).

For \(r<T^{-1}\), the part up to \(u=2/T\) is \(O(T)\) since \(|g_k'(u)|\ll T^2 u\) and
\(\cosh u-\cosh r\gg u^2-r^2\). Beyond \(2/T\) the reciprocal square root is \(O(1/u)\)
with derivative \(O(1/u^2)\) on the support, and integrating the oscillatory term by
parts once gives \(O(T)\), including its boundary. This proves~\eqref{eq:60}. The
weights cut to \(P^{-b}<r\le1\) have supremum plus total variation \(O(P^{b/2})\).

\paragraph{Unfolding and elliptic points.}

Let \(F_0\) be convolution by \(f\) on lifted functions. The kernels of \(F_0\) and
\(T_n F_0\) on \(X\) are respectively
\[
      \sum_{\gamma\in\Gamma} f(d(z,\gamma w)),\qquad
      n^{-1/2}\sum_{a\in\mathcal D_n} f(d(z,a w)).
 \tag{62}\label{eq:62}
\]
Indeed the first is unfolding, and for the second use \(d(az,w)=d(z,\bar a w)\) and the
bijection of left with right cosets by conjugation.

To justify unfolding, the order is discrete and the elements of norm one moving a
compact set into a fixed neighborhood are bounded by~\eqref{eq:17} and the triangle
inequality, hence finite. A measurable fundamental domain up to null sets is obtained by
choosing a center with trivial stabilizer and its nearest orbit cell. Such a center
exists since the group is countable and nonidentity fixed-point sets are null. Ties are
on a countable union of bisectors, also null. Compactness gives bounded covering radius.
The kernel sums are locally finite by the same bound or the finite coset decomposition.
Integration thus counts elliptic fixed points with the full group sum, with no extra
factor in the pointwise formula.

Both kernels in~\eqref{eq:62} are real symmetric, and the plane convolution commutes
with all translations by isometries, hence \(F_0\) commutes with the Hecke sums. The
latter also follows directly by changing variables in the plane integral of the finite
sum of translates. The prime eigenvalues are real since \(T_p F_0\) is symmetric and
\(h_f(T)\) is real and nonzero for large \(T\).

For a real linear combination \(\mathcal A\) of the Hecke operators, the squared norm of
the kernel row of \(\mathcal A F_0\) at \(z\) is the diagonal kernel of \(\mathcal A^2
F_0^2\) by symmetry. Here \(F_0^2\) is the operator with plane kernel \(k\) by composing
the two integrals on lifts. Continuous kernels agreeing as operators on \(X\) agree
pointwise, since testing against bumps in the two variables detects a nonzero continuous
difference. This is the positivity used below.

\section{Amplification and comparison of exponents}\label{sec:11}

\paragraph{The amplifier.} There are \(\gg P/\log P\) primes in \([P,2P]\). For
completeness let \(\vartheta(X)=\sum_{p\le X}\log p\). The binomial upper bound
\(\binom{2n}{n}\le4^n\) gives \(\vartheta(X)-\vartheta(X/2)\le X\log 2+O(\log(2X))\) by
rounding, hence \(\vartheta(X)\le2X\log2+O(\log^2(2X))\) by summing. For \(n=\lfloor
P\rfloor\) the central binomial is at least \(4^n/(2n+1)\). Primes up to \(\sqrt{2n}\)
contribute \(O(\sqrt n\log n)\) to its logarithm, since the floor difference for each
prime power is at most one. Larger primes have exponent at most one, with none for
\(2n/3<p\le n\) by the same floor difference. Subtracting the upper bound for
\(\vartheta(2n/3)\) gives the assertion.

Write \(\lambda_\phi(n)\) here for the eigenvalue of~\eqref{eq:15}. If at least half the
primes have \(|\lambda_\phi(p)|\ge1/2\), take those primes as \(\mathcal P\) with
\(e=1\). Otherwise take the complementary set with \(e=2\), using
\(\lambda_\phi(p^2)=\lambda_\phi(p)^2-1\). In the second case
\(|\lambda_\phi(p^2)|>3/4\) on the selected primes.
Thus in either case
\[
 \eta_p=\operatorname{sgn}\lambda_\phi(p^e),\qquad
 \mathcal A=\sum_{p\in\mathcal P}\eta_p T_{p^e},\qquad
 |\lambda_\phi(\mathcal A)|\gg P/\log P .
 \tag{63}\label{eq:63}
\]
\paragraph{The compact pre-trace inequality.}

Pair the kernel row of \(\mathcal A F_0\) with \(\phi\). Cauchy--Schwarz, \eqref{eq:16}
and~\eqref{eq:62} give the compact pre-trace inequality
\[
 \begin{aligned}
 |h_f(T)\lambda_\phi(\mathcal A)\phi(z)|^2
    &\le \sum_{\substack{p,q\in\mathcal P\\p\ne q}}
        \eta_p\eta_q K_{(pq)^e}
       +\sum_{p\in\mathcal P}\sum_{j=0}^e K_{p^{2j}},\\
 K_n&=\frac1{\sqrt n}\sum_{g\in\mathcal D_n} k(r_z(g)).
 \end{aligned}
 \tag{64}\label{eq:64}
\]
The distinct prime pairs are ordered. There has been no use of a local parameter bound
or spectral expansion.

For \(1\le R=\sqrt n\le4P^2,\ T^{-1}\le u\le1\), \eqref{eq:18} and~\eqref{eq:60} imply
\[
     R^{-1}\sum_{\substack{g\in\mathcal D_n\\ r_z(g)\le u}}
              |k(r_z(g))|
      \ll_\epsilon P^\epsilon \big(T/R+\sqrt T\,R\,u^{1/6}\big).
 \tag{65}\label{eq:65}
\]
In fact in a dyadic shell of upper radius \(v\) above \(T^{-1}\) the two terms are
\(O_\epsilon(P^\epsilon\sqrt T(R^{-1}v^{-1/2}+R v^{1/6}))\). Sum the geometric series
from the two ends. The ball of radius \(T^{-1}\) satisfies the same bound at that radius
by~\eqref{eq:18} and the first entry of~\eqref{eq:60}.

\paragraph{Separating the radii.}

Divide \eqref{eq:64} by the squared amplification and \(|h_f(T)|^2\), costing
\(O(P^{-2}\log^2 P)\). The equal-prime terms by~\eqref{eq:65} cost
\(O_\epsilon(P^\epsilon P^{-1}(T+\sqrt T P^2))\). For \(e=1\) the distinct-prime
contribution has \(R\asymp P\), so it costs \(O_\epsilon(P^\epsilon(T/P+\sqrt T P))\).

For \(e=2\) it has \(R=m=pq\). Up to \(P^{-b}\) use \eqref{eq:65}, giving
\[
              \ll_\epsilon P^\epsilon
                     \big(T/P^2+\sqrt T P^{2-b/6}\big).
 \tag{66}\label{eq:66}
\]
Beyond that radius the error \(O(r^{-1})\) in~\eqref{eq:60} costs
\(O_\epsilon(P^{2+b+\epsilon})\) by~\eqref{eq:18} and normalization. For the two main
terms use \eqref{eq:24} with the cut weights of Section~\ref{sec:10}. The two orders of
the primes and the two signs of a quaternion contribute only fixed factors. We take
absolute values after summing at a given \(m\), and use \(1/m\le P^{-2}\). The resulting
cost is
\[
        \ll_\epsilon P^{-2}\log^2 P\, P^{-2}\sqrt T\,
                    P^{6-b+\epsilon}
        \ll_\epsilon \sqrt T\,P^{2-b+\epsilon}.
 \tag{67}\label{eq:67}
\]
The absolute kernel estimate at radius one would give \(\sqrt T P^2\).
Cancellation changes this to \(\sqrt T P^{2-b}\) for the outer range.
For the inner range, the exponent \(2/3\) in~\eqref{eq:18} combines with the
singularity \(u^{-1/2}\) to give \(u^{1/6}\). The constant term in
\eqref{eq:18} contributes \(T/R\) down to the ball of radius \(T^{-1}\). Thus
the near-return term \(\sqrt T P^{2-b/6}\) determines the final scale.
We obtain on the entire compact quotient
\[
      |\phi(z)|^2\ll_\epsilon P^\epsilon
       \big(T/P+\sqrt T P^{2-b/6}\big)
       =P^\epsilon O_\epsilon\big(P^{5-\xi}+P^{5-\xi/2-b/6}\big).
 \tag{68}\label{eq:68}
\]
\paragraph{The two margins.}
Passing from \(\lambda\) to \(T\) and squaring the norm multiplies
the eigenvalue saving by four. The desired squared exponent in \(P\) is
\((6-\xi)(5/6-4\delta)\). Its excesses over the two exponents before losses are
\[
 \begin{aligned}
 M_1&=\xi/6-4\delta(6-\xi)>0,\\
 M_2&=b/6-\xi/3-4\delta(6-\xi)>0 .
 \end{aligned}
 \tag{69}\label{eq:69}
\]
Substituting the exact parameters gives
\begin{equation*}
 \begin{aligned}
 (6-\xi)(5/6-4\delta)-(5-\xi)
   &=\frac{428}{3}\,10^{-18}+4\,10^{-33},\\
 (6-\xi)(5/6-4\delta)-(5-\xi/2-b/6)
   &=\frac{3928}{3}\,10^{-18}+4\,10^{-33}.
 \end{aligned}
 \tag{O7}\label{eq:O7}
\end{equation*}
Thus \(M_1=\frac{107000000000000003}{7.5\cdot10^{32}}\)
and \(M_2=\frac{982000000000000003}{7.5\cdot10^{32}}\).
Both exceed \(10^{-16}\), so we may take the final combined \(\epsilon=10^{-17}\).
Taking a square root gives \(\|\phi\|_\infty\ll_D T^{5/12-2\delta}\), implying
\eqref{eq:1}.

\paragraph{Bounded spectral parameters.}
The implied constants and the threshold for the large-parameter
argument may be extremely large. For \(1\le T\le T_0\) with fixed \(T_0\), take a single
nonnegative smooth even \(g_f\) of integral one supported where \(|u|<1/(2T_0)\). Then
\(h_f(T)\ge\cos(1/2)\). Equations~\eqref{eq:58} and~\eqref{eq:62} give a bounded
continuous kernel on the compact quotient, whose row norms are uniformly bounded.
Cauchy--Schwarz without amplification gives the required bounded-parameter estimate.
This completes the proof of the theorem.\hfill\(\square\)
\appendix
\section{Finite arithmetic checks}\label{sec:checks}

The following examples give independent tests of some identities and
exponent comparisons. None enters the proof of the theorem. All the
computations use integer or rational arithmetic.

\paragraph{A maximal order of reduced discriminant six.}
Use \(i^2=-1\), \(j^2=3\), \(k=ij=-ji\) and basis
\(1,i,j,(1+i+j+k)/2\). The real splitting sends \(i\) to the quarter turn
and \(j\) to \(\operatorname{diag}(\sqrt3,-\sqrt3)\). The absolute trace
determinant is \(36\). If a proper over-order existed, the quotient of
lattices would contain an element of prime order \(\ell\), represented by
\(x/\ell\) with \(x\) nonzero modulo \(\ell\). Its trace pairing against
the order would be integral and \(Q(x)\equiv0\bmod\ell^2\). Thus
\(\ell\) would divide the trace determinant. Testing the trace-dual
residues at \(2\) and \(3\) excludes such a vector. The norm condition
modulo \(\ell^2\) is independent of the lift of a trace-dual residue
because the order is closed under conjugation.

Testing primitive residues in the standard coordinates modulo \(8\)
and \(9\) proves anisotropy at \(2\) and \(3\), respectively. The
radical indices are \(4\) and \(9\), and the unit norms cover the units
modulo \(16\) and \(27\). For each prime \(\ell\ge5\), the squares and
the numbers three minus a square each have \((\ell+1)/2\) elements
modulo \(\ell\). Hence \(r^2+s^2=3\bmod\ell\) has a solution, with
a nonzero coordinate giving simple lifting. Keeping the quarter turn
for \(i\), the matrix with rows \((r,s),(s,-r)\) for \(j\) gives the
splitting. The four basis matrices are independent since the trace
determinant is a unit. The program tests these maps at
\(5,7,11,13,17,19\). Independently of the column-kernel test, it
enumerates chains of split row lattices for \eqref{eq:16} for equal
and distinct primes from \(\{5,7\}\) at powers one and two.

\paragraph{Products and rotations.}
In doubled standard coordinates \((A,B,C,D)\), the enumeration
takes \(Q(g)=35^2\) and \(C^2+D^2\le35^2\), with both signs.
There are \(15{,}788\) elements and \(19{,}904\) factorizations using
\(48\) right ideals. Grouping by the content of \(g\) makes the excess
multiplicity in \eqref{eq:26} visible.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Content & \(1\) & \(5\) & \(7\) & \(35\) & Total \\
\midrule
Elements & \(15{,}104\) & \(416\) & \(264\) & \(4\) & \(15{,}788\) \\
Factorizations & \(15{,}104\) & \(2{,}496\) & \(2{,}112\) & \(192\) & \(19{,}904\) \\
\bottomrule
\end{tabular}
\end{center}
The Gaussian axis \(i\) gives \(12\) exact returns. The Eisenstein
axis \(s_0=3i+j+k\) gives \(6\), with \(s_0^2=-3\) and
\((1+s_0)/2\) in the order. Conjugating \(i\) by \(100000+j\)
gives a nearby axis with \(10\) strictly displaced returns satisfying
\(0<\sinh^2(r/2)<10^{-6}\).

\paragraph{Shifts and differentiation.}
In \(2{,}144\) triple tests the covolume obtained by unimodular
kernel reduction agrees with the minors formula \eqref{eq:31}.
In \(2{,}084\) of these tests the integral span of the two normals
requires saturation. The program also compares the polynomial
recurrence \eqref{eq:42} with a squared Taylor series through order
\(25\) at \(t=1\) on \eqref{eq:43}, prints each differencing exponent
and checks both margins in \eqref{eq:O7}. These finite tests give no
estimate for the implicit constants or the asymptotic density of good
samples. They cannot certify a statement about the infinite spectral
family or replace independent review of this preprint.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.
\end{document}